\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Projection lifts and a 731-set bound for Frankl's conjecture},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={union-closed sets, Frankl conjecture, minimum counterexample, projections, entropy}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\rev}{4dae46b2d95d8808e1bd28dad5875a4a81df3027c6b1a202bc14c7fad6ac5402}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}
\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf1}
\newcommand{\ep}{\varnothing}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\Rstar}{R_{\ast}}
\newcommand{\targ}{T_{\ast}}

\newcommand{\dg}{\operatorname{deg}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip

\begin{center}
{\LARGE\bfseries\color{ink}Projection lifts and a 731-set bound\\[3pt] for Frankl's conjecture\par}
\medskip
{\large Shenhao Huang} \quad
\href{https://orcid.org/0009-0009-0442-9959}{\small ORCID 0009-0009-0442-9959}\\
\smallskip
29 December 2026
\end{center}
\begin{abstract}
Suppose a finite union-closed family has nonempty union and every
point occurs in strictly fewer than half its members. We argue that
such a counterexample to Frankl's conjecture has at least 731 members
and at least three distinct incidence columns of degree at least 365.
The computer-assisted proof treats the fifteen odd sizes from 701 to 729. On sixteen points a second projection
provides pairs that can differ in two coordinates. We lift these pairs
in a fixed order that preserves both their input entropy and a
simultaneous estimate of their output entropy. In larger dimensions a
change of reference measure lets us use an internal row count without
losing the divergence needed for the pair estimates. On fifteen points
we use fifteen edges per direction even before the last seven positions.
The argument depends on earlier size and projection bounds and on finite
inequality checks. It leaves the general conjecture open.
\end{abstract}
\noindent\small\textbf{MSC 2020} \enspace 05D05 \qquad
\textbf{Keywords} \enspace union-closed sets, entropy, projection, minimum counterexample

\smallskip\noindent\textbf{Status.} Primarily AI-generated by OpenAI Codex, including mathematical
reasoning and exposition. No independent human peer review or complete formal
verification. The accompanying \src{rows/band.md}{research note} and
\src{rows/verification.md}{computation instructions} are part of the argument.
\normalsize

\section{Statement and inputs}
A family $\F$ of subsets of a finite set is union-closed if it contains
$A\cup B$ whenever it contains $A$ and $B$. Use the union of the members
as the ground set $\Omega$. Write $d_i$ for the number of members
containing $i$. A \emph{strict counterexample} has $\Omega\ne\ep$
and $2d_i<|\F|$ for every $i$. We call members rows and the incidence
vectors of the points columns. The same statements apply to a finite
family of possibly infinite sets after merging equal incidence columns.

\begin{theorem}\label{size}
Every strict counterexample has at least $731$ rows and at least
three distinct columns of degree at least $365$.
\end{theorem}

The question originates in Frankl's conjecture, surveyed in~\cite{survey}.
Long~\cite{long} gives a 601-row bound and also studies the ground size.
We use the earlier 653-row calculation~\cite{previous} through its
extension to 701 rows~\cite{proj}. The argument below retains the
fifteen-point case. It does not require a separate exclusion of that
ground size. Our use of two independent random rows goes back to
Gilmer~\cite{gilmer}. The one-bit inequality we use is due to
Chase and Lovett~\cite{chase}.

Suppose a strict counterexample with at most $730$ rows exists.
Minimize the number $m$ of rows globally and then the number $n$ of
columns. An even minimum is impossible. Deleting a minimal row preserves
closure and leaves all degrees at most $m/2-1$, with a nonempty union
since $m>2$. If necessary replace a minimal row by $\ep$. Closure and
strict failure persist, and any loss or identification of columns would
contradict minimality. No singleton can occur, since union with it
injects omissions into occurrences. A two-point row similarly injects
rows missing both points into rows containing both, which would force
the two degrees to sum to at least $m$.

Order the columns by inclusion of their supports. For each $i$ the
\emph{mark} $M_i$ is the largest row missing $i$, the union of all such
rows. It is nonempty by the degree bound. The points outside $M_i$
are exactly those whose columns are contained in column $i$, so the
marks are distinct. A maximal column occurs in every other mark and
in the top row $\Omega$.

\paragraph{Earlier inputs.}
We invoke the exclusion through fourteen points used in~\cite{previous,proj}
and Theorems 1 and 2 of~\cite{proj}. The precise data we need are
\[
 m_0=701\le m=2D+1\le M=729,\qquad 15\le n\le D,\qquad d_i\le D .
\]
An $i$-edge has the form $(A,A+i)$ with $i\notin A$ and both rows
present, where $A+i=A\cup\{i\}$. The number of edges equals the
number of rows lost on erasing $i$ and identifying duplicates.
\begin{itemize}
\item For $n=15$ every direction has at least fifteen edges.
\item For $n=16$ deleting any two columns loses at least seventeen rows.
If the first deletion costs $5,6,7$ rows, respectively, the second
costs at least $12,11,11$ rows, respectively.
\end{itemize}
These projection assertions concern the chosen minimum. We do not
impose minimality on a projected family.

\paragraph{The degree conclusion.}
Once the size assertion holds, take any strict counterexample, merge
equal columns and write $d_3^*$ for the third largest remaining degree.
There are at least three columns by the size bound. Following~\cite{long},
delete a row minimal among those through a point of degree exceeding
$d_3^*$ while such a point remains. No such row is a union of two
retained rows. Only two columns can exceed $d_3^*$ initially, so
their total excess is at most $|\F|-1-2d_3^*$ and decreases at each step.
Delete minimal rows until $2d_3^*+1$ remain. The union is nonempty
since $d_3^*\ge1$. This strict counterexample yields $2d_3^*+1\ge731$.

\paragraph{Strategy for the size conclusion.}
The row estimate in Section~\ref{budget} gives an upper bound on a
sum of nonnegative quantities. To contradict it we need lower bounds
that hold simultaneously. One source is the entropy of a bit when
the preceding columns have been revealed. A true edge keeps that bit
uncertain even after conditioning on every other column. A projected
edge retains uncertainty only if the erased bit has yet to be read.
This determines the order used on sixteen points. The second source
is a divergence on the output rows. Section~\ref{suffix} modifies its
reference on selected rows, and Section~\ref{merge} distributes the
remaining divergence across several directions.

\section{Two bases covering the columns of large degree}\label{cover}
Here we give the structural estimate needed to price five edges even
when more are present. It extends the small-edge argument
of~\cite[Lemma 11]{long}. See also the
\src{rows/cover.md}{covering argument} and the
\src{rows/bottom.md}{five-edge diagram}.

\begin{lemma}\label{bases}
Fix $i$. The lower endpoints, called bases, include $M_i$ and four
distinct proper subsets $L,N,B,C$ of $M_i$, with both $L,N$ properly
below both $B,C$. Every $x\ne i$ outside $B\cup C$ satisfies
$d_x\le D-2$. If there are exactly five edges then, after relabelling,
$L\subsetneq N$, $B,C$ are incomparable and $B\cup C=M_i$.
\end{lemma}
\begin{proof}
Write $Q$ for the rows omitting $i$, $P$ for the bases, $e=|P|$
and $G$ for the projection away from $i$. We have $e>0$ by minimality
in $n$. The union of a base with a row of $Q$ is a base, so $M_i\in P$.
For $x\ne i$ put
\[
 \delta_x=D-d_x,\qquad j_x=d_P(x),\qquad
 \alpha_x=D-d_G(x)=\delta_x+j_x,\qquad a=\min_{x\ne i}\alpha_x .
\]
Choose $y$ with $\alpha_y=a$ and smallest possible $j_y$. Minimality
in $m$ gives $2a<e$ because $|G|=2D+1-e$. At least $e-j_y$ upper
endpoints omit $y$. Hence at least
$d_y-(D-e+j_y)-j_y=e-a-j_y\ge e-2a$ rows of $Q\setminus P$
contain $y$. Delete the first $e-2a$ of these in increasing size
from $G$. Every projected subrow of a member of $Q\setminus P$
is itself in $Q\setminus P$, since an upper preimage would force
an upper neighbour by union. Thus closure persists. The projected
top survives since it has an upper preimage.

Of the $2(D-e+a)+1$ remaining rows some point $z$ belongs to more
than $D-e+a$, by minimality. Thus $\alpha_z<e-a$, and some deleted
row $X$ omits $z$, since deleting $e-2a$ occurrences would have
sufficed. Outside $M_i$ every other point requires $i$ and misses
all $e$ upper endpoints. Hence $y,z\in M_i$. Since $j_y,j_z<e$,
each of the following unions includes a base and is itself a base.
\[
 B=\bigcup\{R\in Q:z\notin R\},\qquad
 C=\bigcup\{R\in Q:y\notin R\}.
\]
Both are proper subsets of $M_i$, and $y\in X\subseteq B$. In
particular $a\ge j_y\ge2$, giving $e\ge5$.

At least $e+1-j_y-j_z\ge2+\delta_y+\delta_z$ bases omit both $y,z$,
since $M_i$ contains both. These lie properly below $B$ and inside
$C$. If $z\notin C$, all $e-j_y$ bases missing $y$ omit both points,
so removing $C$ leaves at least $e-j_y-1\ge a\ge2$ choices.
Otherwise all the bases counted are properly below $C$. Select $L,N$
as asserted. For $x\ne i$ outside $B\cup C$, every row of $Q$ through
$x$ contains $y,z$. The base $B$ witnesses $j_x<j_y$, so the tie rule
gives $\alpha_x>a$. Consequently $d_y-d_x=(\alpha_x-a)+(j_y-j_x)\ge2$.

Finally $e=5$ forces $j_y=a=2$ and $\alpha_z=j_z=2$ by the tie rule.
As $B,L,N$ miss $z$, it lies in $C$. Then $B\cup C=M_i$ since only
two bases contain $y$. The union $L\cup N$ misses both $y,z$, so is
one of $L,N$. This gives the stated order.
\end{proof}

For nonnegative weights summing to one write $s_A=\sum_{i\in A}w_i$
and $\sigma=\sum_iw_i(D-d_i)$. Inclusion-exclusion gives
\begin{equation}\label{coverage}
 s_B+s_C-\tfrac12(s_L+s_N)+\tfrac12\sigma\ \ge\ 1-w_i .
\end{equation}
Indeed $\sigma/2$ pays for points outside $B\cup C$ other than $i$.
With exactly five edges one can omit $\sigma/2$ if the weights are
supported on maximal columns, since $s_{M_i}=1-w_i$.

\section{The entropy budget}\label{budget}
The notation in this section follows the earlier row argument
of~\cite{previous,proj}. We reproduce the reduction to specify which
terms the new estimates may spend.
\subsection{Weights and the row estimate}
Use natural logarithms. Let $w$ be a nonnegative unit vector in
$\ell^1$ supported on maximal columns. Set $s_A=\sum_{i\in A}w_i$.
Choose $w$ to minimize $\sum_A\int_{s_A}^1 F(u)\,du$, with
$F(u)=\exp(-1.78u-3.27u^2)$. Use $L_0=1.46$. Let
\[
 f_{\ep}=L_0,\quad f_A=F(s_A)\ (A\ne\ep),\quad
 mh=\sum_A f_A,\quad \nu(A)=f_A/(mh).
\]
Take independent $X,Y$ of law $\nu$ and write $\pi$ for the law of
$Z=X\cup Y$. Set $p=\E s_X$, $q=1-p$, $W=\E s_X^2$,
$\varphi=(1+\sqrt5)/2$, $\lambda=\varphi q$.
The derivative toward any maximal column gives
$\sum_A F(s_A)(\ind_{i\in A}-s_A)\le0$.
The empty term vanishes. Thus all column probabilities are at most
$p$, with equality on the support of $w$. Since $F$ decreases,
$p$ is at most the uniform mean score, hence $p<1/2$.
Jensen's inequality gives $h\ge e^{-5.05/2}>.070$.
Also $F(u)\le1/(1+u)\le1-u/2$, and $\sum_A s_A\ge5$ by
the marks, so $h<1$. We have $p^2\le W\le p$ and
\begin{equation}\label{inputentropy}
 H(X)=\log(mh)+1.78p+3.27W-L_0\log L_0/(mh),\qquad
 m\pi_{\ep}=L_0^2/(mh^2).
\end{equation}

Write $\Gamma=H(Z)-\lambda H(X)$ and $\Gamma_I$ for the corresponding
difference on a prefix $I$. With $b,b'$ the input and output
conditional entropies of a bit given their respective earlier bits,
write $\Delta=b'-\lambda b$. If $x,y$ are independent copies of the
conditional input absence probability, then $b'\ge\E h_2(xy)$ by
conditioning on both input histories. By~\cite[Corollary 3.2]{chase}
\[
 h_2(xy)\ge \tfrac{\varphi}{2}\{xh_2(y)+yh_2(x)\},
\]
so $\Delta\ge0$. Here $h_2$ denotes binary entropy in nats.

We use the row inequality of~\cite[\S3]{previous}. To specify
the inputs, let $T_{ij}=\Pr(i\in X,j\notin X)$, sampling $i,j$
independently with weights $w$. Then $\E T_{ij}=p-W$,
$\E s_Z=2p-p^2$ and $\E s_Z^2=p^2+2qW+\E T_{ij}^2$.
To see the second moment formula, average the identity
$\Pr(i,j\in Z)=1-2q^2+(q-T_{ij})^2$.
The auxiliary triples of functions and constants satisfy
$\E P_j(s_Z)\ge2h\E H_j(s_X)-h^2\xi_j$.
They are the exponential and power tests of that section.
For $P_j=e^{-bs}$, $b>0$, take $H_j=ae^{-ds}$ and
$\xi_j=a^2e^{(b-d)^2/b}$. Draw a Poisson number $K$ of columns of mean
$b$ with replacement according to $w$. If $Q$ is the conditional
probability that $X$ misses them all, expand the nonnegative expectation
of $(Q-ah e^{b-d}(d/b)^K)^2$.

For the power tests with $P_j=(1-s)^k$, $k\ge2$, put $\bar s=1-s$, $D_k=\binom k2$ and take
\[
 H_j=a\bar s^k+D_k(a'/14)s\bar s^{k-1},\qquad
 \xi_j=a^2+(n-1)D_k(a'/14)^2 .
\]
Decompose $(\sqrt{w_i}\ind_{i\notin X})_i=\bar s_X(\sqrt{w_i})_i+z_X$
orthogonally. Then $\|z_X\|^2=s_X \bar s_X$, where $\bar s_X=1-s_X$. Expand $\bar s_Z^k=(\bar s_X \bar s_Y+\langle z_X,z_Y\rangle)^k$.
Each expected term is a nonnegative multiple of a squared tensor norm.
Keep orders zero and two, using rank at most $n-1$ for the second
moment matrix, to obtain
\[
 \E \bar s_Z^k\ge(\E \bar s_X^k)^2+
 \frac{D_k}{n-1}(\E s_X\bar s_X^{k-1})^2 .
\]
Take tangents at $ah$ and $(n-1)a'h/14$ respectively.
On each box of $(p,h,W)$ the row certificate specifies
\begin{align*}
 P(u)&=c+Au-Bu^2+\sum_j\beta_jP_j(u),\qquad V(u)=\exp P(u),\\
 J(u)&=V(u)-tu-F(u)\left[z+u_1u+u_2u^2+2\sum_j\beta_j H_j(u)\right].
\end{align*}
Here $B,t,r_0,\beta_j\ge0$ and
$c_0\ge\sup J$, $c_2\ge\sup_u(J(u)-r_0(1-u))$ on $[0,1]$.
Put $g(u)=c_0-J(u)$, $\ell(w)=c_2+r_0w-J(1-w)$,
$D_0=z+2\sum_j\beta_j H_j(0)$ and
$\sigma=\sum_i w_i(D-\dg(i))$.
Since the weights are supported on maximal columns,
$s_{M_i}=1-w_i$. The upper endpoint $M_i+i$ therefore has score
one even if it is a proper subset of $\Omega$. Call rows other than
$\ep,\Omega$ and the marks ordinary. Set
\begin{align*}
 mQ_m&=Dt+(m-n-2)c_0+nc_2+J(0)+J(1)+r_0-(L_0-1)D_0,\\
 mD_J&=t\sigma+\sum_{A\ {\rm ordinary}}g(s_A)+\sum_i\ell(w_i).
\end{align*}
Write $D(a,v)=a\log(a/v)-a+v$, continuously extended at $a=0$.
Split $\sum_A D(\pi_A,V(s_A)/m)=R_0+\Rstar$ into the empty and
nonempty terms. Expanding this sum and using the moment bounds gives
\begin{equation}\label{master}
\begin{aligned}
0\ge {}& 1+\lambda H(X)-\log m+c+A(2p-p^2)-B(p^2+2qW)\\
 &-h^2\sum_j\beta_j\xi_j-h(z+u_1p+u_2W)-Q_m\\
 &+\Gamma+R_0+\Rstar+D_J-B\E T_{ij}^2 .
\end{aligned}
\end{equation}
For clarity, the two expressions used in this expansion are
\begin{align*}
 \sum_A D(\pi_A,V(s_A)/m)
   &=\log m-H(Z)-\E P(s_Z)-1+\tfrac1m\sum_A V(s_A),\\
 \tfrac1m\sum_A V(s_A)
   &=Q_m-D_J+h(z+u_1p+u_2W+2\sum_j\beta_j\E H_j(s_X)).
\end{align*}
The correction to $Q_m$ occurs only at $\ep$, even if some nonempty
rows have score zero.

\subsection{Finite prefix estimates}
The comparisons of Long~\cite{long} and their
\src{rows/triples-zh.md}{adjusted forms} use at most three
positive-weight columns. As in~\cite[\S4]{previous}, choose a
prefix maximizing the adjusted gain, allowing the empty prefix.
Repetitions in $I$ count once in the reading order.
On designated triples set
\[
 \Gamma_I^*=\Gamma_I-.00132\pos{H_0-H(X_I)}
                 -c_*\ind_{\{\Pr(X_I=0)\ge.200\}} .
\]
Here $H_0,c_*\ge0$ are local parameters. Other prefixes keep their
specified unadjusted gain. The finite input is a lower bound on
$\Gamma_I^*-B\E T_{ij}^2$. The triple comparisons use
$-BC(p-W)-a(p)$ with $C$ fixed and $a$ affine on a specified
domain. The two simpler modes use the empty prefix or a diameter
pair and the \src{rows/eighth.md}{diameter estimates}. The checks
must match the domain, $B$, and both adjustments.

For clarity write $D'=\max T_{ij}$ and $\mu=p-W$. The diameter
pair gives the gain
\[
 H(a,q^2-a,q^2-a,1-2q^2+a)-\lambda H(q-D',D',D',p-D'),
 \qquad a=(q-D')^2 .
\]
Use $\E T_{ij}^2\le D'\mu-\pos{D'-1/3}\pos{\mu-D'/2}$.
Indeed, distances above $1/3$ form a triangle-free graph since
one row separates at most two pairs of a triple. If $u_i$ denotes
the weight of the neighbours of $i$, then $u_i+u_j\le1$ on edges.
Thus $2(\sum_iw_i u_i)^2\le 2\sum_i w_i u_i^2\le\sum_iw_i u_i$
and $\Pr(T_{ij}>1/3)\le1/2$. Combine $T_{ij}^2\le D'T_{ij}$
with $T_{ij}^2\le T_{ij}/3+\ind_{\{T_{ij}>1/3\}}D'\pos{D'-1/3}$.
For the exceptional diameter adjustment with $p\ge.476$, $B\le10$,
we may replace $D'$ by $.465$ in the crude second moment bound
after paying the gain on a pair if $D'>.465$. In this case the
input diagonal has mass at most $.070$, while the off-diagonal output
mass belongs to $[.490,.550]$. Thus
$H_I\le h_2(.070)+\log 2<.948$ and
$H(Z_I)>.688+.490\cdot.693$. Since $\lambda<.848$, this gives
$\Gamma_I>.0875\ge B\mu(D'-.465)$ using $\mu\le1/4$.

For box endpoints denoted by subscripts $-,+$, use the tangent
\[
 MR_0\ge mR_0\ge (1-e^{-v})V(0)-vL_0^2/(m_0h_-^2)
 \qquad (v\ge0).
\]
For $L_0=1.46$ the scaled change at fixed $p,h,W$ apart from
this empty divergence is
\[
 \frac{M}{m}\big[(L_0-1)D_0-\lambda L_0\log L_0/h\big].
\]
If the bracket has lower bound $a$, use $\min(a,Ma/m_0)$.
The target $\targ$ bounds from above minus $M$ times the resulting
lower estimate in~\eqref{master} after setting aside the terms on
the left below. We seek the contradiction
\begin{equation}\label{objective}
 \mathcal L=M(\Gamma-\Gamma_I+\Rstar+D_J+\Gamma_I-\Gamma_I^*)>\targ .
\end{equation}
All four contributions are nonnegative. In particular, by the
chain rule, $\Gamma-\Gamma_I$ is a sum of the $\Delta$ for the
positions read after $I$. We keep $M\Delta$ throughout. For
$\Rstar,D_J$ we may lower the multiplier to $m$, so that each
nonempty row contributes $D(m\pi_A,V(s_A))$ before merging.
For $n\ge16$ the estimate
accounts for the possible extra columns through $n\le D$. For $n=15$
we count precisely fifteen marks and use $\xi_j(15)$.

For example, on a box with positive prefix charge the adjusted triple
test uses the tangent upper bound $U$ for $H_I=H(X_I)$ and a uniform
lower bound $U_-$ on that tangent. Since $\lambda\ge.00132$,
\[
 -\lambda H_I-.00132\pos{H_0-H_I}
 \ge-\lambda U-.00132\pos{H_0-U_-}.
\]
For three equal-marginal columns the all-zero probability is
$x=1-T_{12}-T_{13}-T_{23}-\Pr(1,2,3\in X)$, by inclusion-exclusion.
The charge $c_*$ is deducted whenever the upper bound on $x$ reaches
$.200$. This includes the boundary. The details of the finite
elimination and the signed averaging inequalities are inputs here,
as in~\cite[\S4]{previous}. The five additional comparisons are
specified and justified in Appendix~\ref{signed}.

\section{Choosing the last positions}\label{suffix}
Take a \emph{free} subset of $k$ columns outside $I$, meaning that no
nonempty row lies inside the subset. Read $I$ first, all remaining
columns outside the subset next (the middle positions), and the free
subset last. Thus on entering the free part a zero input history
selects precisely $\ep$. We use the following
\src{free/pairs.md}{free-set certificates}, valid for every choice
of the indicated number of columns in a strict counterexample.
\[
\begin{array}{lrrrr}
\toprule
\text{Columns chosen}&12&13&14&16\\
\text{Free subset guaranteed}&7&7&8&9\\
\text{Applicable through size}&750&2478&800&1168\\
\bottomrule
\end{array}
\]
Their integer checks use the transversal number of internal rows and
the stability of exterior fibres under union with internal rows. See
the \src{free/verification.md}{certificate instructions} and~\cite{proj}
for details.

Select the low-entropy positions backwards. At step $j$ choose the
lightest remaining free column whose input entropy conditional on all
other columns except those already selected is below $\theta_j$.
Stop when none qualifies. Read the selected $r$ columns in reverse
selection order, after the other $k-r$ free columns. The latter are
called high. Their conditional entropies are at least $\theta_{r+1}$
when present. Removing conditions can only increase entropy and the
thresholds decrease weakly, so the selected weights are nondecreasing
in selection order.
\[
\begin{array}{ccl}
\toprule
n & k & 1000\theta_j\text{ in selection order}\\
\midrule
15&7&55,50,43,37,35,32,26\\
16&7&37,37,37,36,35,32,26\\
\ge16&8&36,35,34,33,32,31,30,26\\
\ge17&9&40,38,36,35,34,33,32,30,26\\
\bottomrule
\end{array}
\]
Fix the group and thresholds before observing $r$. For each resulting
$r$ one may use any certified lower bound.

\subsection{Branches according to the prefix}
The field \texttt{charge} in the \src{rows/band.cjs}{generator}
determines which prefix guarantee is available. A negative value
signals that the extra
all-zero correction cannot be assumed.

\paragraph{Fifteen columns.} Use a free seven among twelve columns
outside $I$ at the full target.

\paragraph{Sixteen columns.} With negative \texttt{charge} use seven
free among thirteen. With zero \texttt{charge} the prefix has at most
two distinct columns, leaving eight free among fourteen. With positive
\texttt{charge} test eight at the full target whenever available,
including for the empty prefix and the unadjusted pair. For adjusted
lists with $x=\Pr(X_I=0)\ge.200$ we may instead test seven at
$\targ-Mc_*$. For adjusted lists with $x<.200$ take thirteen columns
outside $I$. Either there are eight free or the
\src{free/residues.md}{internal row bound} gives at least 145 nonempty
rows among them. We give the direct estimate for this case below.

\paragraph{At least seventeen columns.}
First try eight among fourteen at the full target. The remaining
alternatives are needed only on boxes with positive \texttt{charge}.
\begin{enumerate}
\item The empty list leaves nine free among sixteen.
\item An adjusted list with $x\ge.200$ leaves eight free and pays $Mc_*$.
\item For an adjusted list with $x<.200$ take fourteen columns outside
the list. Use a free nine or the 119-row estimate below.
\item For an unadjusted diameter pair take fifteen columns outside
the pair. The distance exceeds $C$, and the checker requires
$p_-+C\ge.610$ here. Hence $x\le.390$. Use a free nine or the
283-row estimate below.
\end{enumerate}

\subsection{The internal counts}
If $n'$ columns have no free nine, the nonempty rows internal to them
have transversal number at least $d=n'-8$, by complementation.
Removing unused columns preserves that number. At full support the
\src{free/nine.py}{internal calculation} uses the linear inequalities
of \src{free/pairs.md}{the free-set proof} with its local caps, shifts
and \src{free/residues.md}{residue counts}. The objective is one per
nonempty row. Positive multipliers combine the inequalities into the
following lower bounds, with final rounding up by integrality.
\[
\begin{array}{rrrrrr}
\toprule
n'& d&\text{Inequalities}&\text{Positive}&
10^{10}\times\text{bound}&\text{Rows}\\
\midrule
14&6&16\,137&1477&1\,182\,955\,594\,033&119\\
15&7&28\,495&2365&2\,824\,520\,222\,180&283\\
\bottomrule
\end{array}
\]
For smaller support, the \src{free/balance.md}{free-half theorem}
through 2084 rows forces support at least twelve for $d=6$ and
thirteen for $d=7$. With $d=6$ the support counts at twelve and
thirteen are at least 208 and 145, respectively. With $d=7$ they
are at least 539 and 398 on thirteen and fourteen. These are the
\src{free/residues.md}{previous support bounds}.

\subsection{Changing the reference without spending the divergence}
Write $\mathcal A$ for the nonempty internal rows. In these cases
$I$ contains at least two distinct positive-weight columns, so these
rows are ordinary. Put $R_A=m\pi_A$ and $V_A=V(s_A)$. The zero
output prefix occurs exactly when both inputs have zero prefix.
Thus for $x\le x_+$,
\[
 \sum_{A\in\mathcal A} F(s_A)\le Mh_+x_+-L_0,\qquad
 \sum_{A\in\mathcal A} R_A\le M x_+^2.
\]
In the thirteen-column case take $x_+=.200$. For $t',v\ge0$ let
$0\le b_*\le\inf_s(V(s)+g(s)+t'F(s))$. The tangent
$D(R,V)\ge(1-e^{-v})V-vR$ gives
\[
 m(\Rstar+D_J)\ge (1-e^{-v})
  \{145 b_* -t'(Mh_+x_+-L_0)\}-vMx_+^2.
\]
Test $t'=.25,.50,\ldots,12$ and $v=.1,.2,\ldots,3$. One successful
pair suffices and no further suffix contribution is used here.

In cases 3 and 4 for $n\ge17$ we will also need to use pairs in a
free eight. The following identity keeps a divergence available.
\[
 D(R_A,V_A)=D(R_A,e^{-v}V_A)+(1-e^{-v})V_A-vR_A .
\]
On $\mathcal A$ replace $V_A$ by $e^{-v}V_A$ and elsewhere keep the
original reference. Take $z\ge0$ with
$z\le\inf_{0\le s\le1}((1-e^{-v})V(s)+g(s)+t'F(s))$.
After reserving all the resulting nonempty divergences we may still
deduct from the target
\begin{equation}\label{retained}
 |\mathcal A|z+t'L_0-t'Mh_+ x_+-v Mx_+^2 .
\end{equation}
This follows by summing the identity with the ordinary slack on
$\mathcal A$ and using the two mass bounds. Use the parameters
\[
\begin{array}{ccccc}
\toprule
n' & |\mathcal A|\text{ at least} &x_+ &v &t'\\
\midrule
14&119&.200&.55&1.25\\
15&283&.390&.50&1.40\\
\bottomrule
\end{array}
\]
If necessary, take eight free among fourteen outside $I$ for the
remaining target. On ordinary pairs use the smaller reference at
both endpoints by monotonicity of the gain in Section~\ref{merge}.
The mark and its neighbour keep their original references, since
both contain a positive-weight prefix column. The input law is
unchanged. We spend no more ordinary row slack in these branches.

\section{Conditional entropy estimates}\label{scalarsection}
We give the analytic details of the estimates imported
from~\cite[\S5]{previous} to specify how they apply to a pair that
changes two bits. Here $x$ denotes a conditional absence probability,
independent of the earlier notation for a prefix probability.
\paragraph{A scalar bound.}
For $a(x)=h_2(x)/x$ the \src{rows/verification.md}{scalar checks}
certify lines $(c',k')$ with $0\le c'<.38196$ and
$a(x^2)\ge a(x)(\varphi+c'-k'a(x))$ on $0<x<1$.
Let $x$ again denote the conditional absence probability of a bit,
$d_x=\Pr(x=1)$ and $Q=1-p_+$. For any
$0\le d'\le\min(d_x,Q)$ we have
\begin{equation}\label{scalar}
 \Delta\ge b\{.38196d'+c'(Q-d')-k'b\}.
\end{equation}
Indeed the two cross terms with $x=1$ give $2d_x b$.
If $b>0$, reweight histories with $x<1$ by $x$, normalizing by
$v=\E x-d_x$. The new variable $R$ satisfies $\E a(R)=b/v$.
For $0<c\le1$, $a(cx)$ is convex as a function of $a(x)$.
The derivative ratio $\log(1-cx)/(c\log(1-x))$ is the average of
$c^{j-1}$ with weights proportional to $x^j/j$, nonincreasing in $x$,
while $a(x)$ decreases. Two applications of Jensen give
$\E a(RR')\ge a(t^2)$ for independent copies and $a(t)=b/v$.
Adding $v^2 a(t^2)$ to the cross terms and using
$\E x\ge q\ge Q$ and $2-\varphi>.38196$ proves \eqref{scalar}.
The case $b=0$ follows directly.

On a free suffix, $d_x\ge L_0/(Mh_+)$. In addition, pooling the input
history pairs $(0,a),(a,0),(a,a)$ for a nonzero history $a$ improves
the output bound. Write $\alpha_a$ for its probability and $x_a$ for
its conditional absence probability. The two groups have masses
$2L_0\alpha_a/(mh)$ and $\alpha_a^2$, and probabilities $x_a,x_a^2$.
Concavity of $h_2(x)+2x^2$ gives an extra amount $J'$ with
\[
 mJ'\ge 2\sum_{a\ne0}
 \frac{\alpha_a x_a^2(1-x_a)^2}{1/(m\alpha_a)+h/(2L_0)} .
\]
At most $m/2$ histories have both values possible. Cauchy--Schwarz
and $h_2(x)\le\log 2-1/2+2x(1-x)$ give
$MJ'\ge(b-.194)_+^2/(1+h/L_0)$.

\paragraph{Several high positions.}
Here are details of the \src{rows/advance.md}{joint estimate}.
For a subsequence of high bits numbered backwards, let $t_a$ count the
rows in the history before bit $j$. The joint entropy of the last $j$
chosen bits on that history is at most $\log\min(t_a,2^j)$ and its
mean is at least $\sum_{i\le j}b_i$ by dropping intervening conditions.
Take nonnegative $\kappa,\lambda',\gamma$ with $s_1=0$,
$0\le s_t\le\min(\kappa\sqrt t,\lambda'/2)$ for $2\le t\le 2^j$
and constant thereafter. With $v=x_a(1-x_a)$ and
$D'=1/(m\alpha_a)+h/(2L_0)$ use
$2v^2/D'\ge4s_{t_a}v-2s_{t_a}^2D'$.
For $t_a>1$ use $4s_{t_a}v\ge\lambda'h_2(x_a)+s_{t_a}-\lambda'\log2$.
Summing and using $\sum t_a=m$ gives
\begin{align*}
 MJ'_j &\ge \lambda' b_j+\gamma\sum_{i\le j} b_i-C_j,\\
 C_j&=2\kappa^2+\max\left(0,\max_{2\le t\le2^j}
 \{\lambda'\log2+(h_+/L_0)s_t^2-s_t+\gamma\log t\}\right).
\end{align*}
The ninth choices for $1000(\kappa,\lambda',\gamma)$ are
$(95,2550,139)$ for $Q\ge.585$ and $(110,2550,145)$ otherwise.
The \src{rows/band.cpp}{high-position recursion} uses these simultaneous
bounds when all chosen entropies are at least $.450$. Otherwise use
the individual estimate below $.450$ on one position and recurse
on the rest. Take the smaller of these two bounds, and the larger
of the result and the sum of the unrestricted individual estimates.
The scalar part in each pooled estimate uses only the bound before
pooling. This prevents the same entropy increase from being counted
twice.

\paragraph{Ambiguous histories.}
Let $\omega=\sum_{j=1}^r w_j\in[l,u]$ and let $w_+$ bound the current
weight above. At step $j$ the weight still unread, including this bit,
is at most $\tau=\min(jw_+,ju/r)$ by the order of selection. Put
\[
 \HH(a,b)=(a+b)\log(a+b)-a\log a-b\log b,\qquad
 v(t)=\exp(-8.32t+3.27t^2).
\]
For simultaneous ceilings $b_i\le y_i$ on the low positions,
\begin{equation}\label{amb}
 \E[x\ind_{\{x<1\}}]\le
 b/\HH(1,v(\tau))+.722\sum_{i<j}y_i .
\end{equation}
Indeed no ambiguous history contains the empty row. Its input masses
have pairwise ratios at least $v(\tau)$ since scores differ by at
most $\tau$. If its absent mass is $a$ and its largest absent row
has mass $ca$, the present mass is at least $ca\,v(\tau)$.
The current entropy thus includes at least $ca\,\HH(1,v(\tau))$.
The entropy remaining on the absent side is at least
$2a(\log 2)(1-c)$ by decomposing the sorted conditional distribution
into uniform initial segments and using
$\log k\ge2(\log2)(1-1/k)$. Sum over histories and use
$.722\cdot2\log 2>1$. Subtracting the right side of \eqref{amb}
from $Q$ gives another lower bound on $d_x$.

\subsection{The input price of a lifted pair}
A local trial first obtains a slope $\Delta\ge z b$ by
\eqref{scalar} and \eqref{amb}. For a common fraction $\eta=1/T$
of output entropy and $\bar\lambda=\varphi(1-p_-)$ this gives
\[
 \Delta\ge\eta b'+\alpha b,\qquad
 \alpha=(1-\eta)z-\eta\bar\lambda .
\]
When $\alpha<0$ use $\alpha b\ge\alpha y_j$.
For a positive coefficient the input entropy can be bounded below
by conditioning on every other column. Each complete edge then
contributes $\HH(F(s),F(s+w))/(mh)$ for its base score $s$ and
direction weight $w$.

\paragraph{Weighted refinement.}
The \src{rows/weighted.md}{weighted calculation} uses
$K_g(x)=\min(h_2(x),g(1-x))$ with a scalar $g>0$.
The kernel
\[
 L_1(x,y)=xh_2(y)+yh_2(x)-h_2(xy)
 =\sum_{k\ge1}\frac{(x-x^{k+1})(y-y^{k+1})}{k(k+1)}
\]
is positive semidefinite by the logarithm series. The 60 diagonal
checks give, for the selected $t>0$ and $A>D>0$,
\[
 L_1(x,x)\le (x+t h_2(x))\{A h_2(x)-(A-D)K_g(x)\}.
\]
The first $x$ on the right may be replaced by $x\ind_{\{x<1\}}$.
Let $U$ bound the mean of that first factor, using \eqref{amb} and
$t y_j$, and write $k_g=\E K_g(x)$. Cauchy--Schwarz for the kernel
and the arithmetic-geometric mean inequality give
$b'\ge2\E[x]b-U(Ab-(A-D)k_g)$ by averaging over independent copies.
Thus for $R'=.38196Q-\bar\lambda/(T-1)$ and $AU\le R'$,
\[
 \Delta\ge\eta b'+(1-\eta)(R'-DU)k_g .
\]
Here $(1-\eta)(R'-AU)(b-k_g)\ge0$ was dropped.
The homogeneous function $\min(\HH(a,b),gb)$ is superadditive.
When $g v(w_+)\ge\HH(1,v(w_+))$, the ratio of present to absent
edge mass is at least $v(w_+)$, so the minimum retains the full edge
entropy. This justifies using the stronger eligible coefficient on
complete edges.

The same argument works for disjoint pairs inside their respective input histories
when the two members may also differ in a later position. For such a
pair replace $w$ by its score increment. Test the cap using an upper
bound for the whole increment. This observation is used for the
diagonals in Section~\ref{lift}.

\section{Merging output histories in groups}\label{merge}
We give the argument for simultaneous estimates, since the order of conditioning
matters when a pair differs on two columns. Scale the output masses by $m$. Within
a block partitioned into nonempty children write $R_j$ for the masses, $V_j>0$ for
their current references, and $R=\sum R_j$. Write $\mathcal H((R_j))=R\log R-\sum
R_j\log R_j$, with zero terms taken by continuity. If $0\le\eta<1$, set
$p'=1/(1-\eta)$ and $B=\|(V_j)\|_{p'}$. Then
\begin{equation}\label{norm}
 \sum_jD(R_j,V_j)+\eta\mathcal H((R_j))
 \ \ge\ \sum_j V_j-B+D(R,B). \end{equation}
With $q_j=(V_j/B)^{p'}$, the difference for $R>0$ is
$(1-\eta)\sum_{R_j>0}R_j\log(R_j/(Rq_j))\ge0$ by the log-sum inequality
since $\sum q_j=1$. It vanishes for $R=0$. The identity also permits $\eta=0$, when the references add. For a two-child merge put $g_\eta(a,b)=a+b-\|(a,b)\|_{p'}$.

As in the \src{rows/lift.md}{feedback argument}, a subset of the low positions
needs to pay from its output entropy. Some middle positions may do so too. Call
them active. Use the following rules.

\begin{itemize}
\item Delete the empty row from the output masses for these estimates. It was
already charged separately. This can only decrease homogeneous conditional
entropies. Every pair used below has two nonempty endpoints.
\item Process groups \emph{from the end of the reading order}. In each group first
keep all inactive coordinates fixed and merge the active ones in any order with one
common $\eta$ for that group. Then sum over its inactive coordinates with $\eta=0$
before the next group. At an active step use \eqref{norm}. Within that group the
sum of the original active $b'$ bounds the joint output entropy on its active
coordinates given all coordinates in earlier reading groups and all inactive
coordinates of the group. This follows from the chain rule by adding the inactive
conditions. It is exactly the conditional entropy required by the reordered active
merges before removing the empty row. In particular, inactive coordinates are never
summed prematurely within their own group.
\item We use $M\ge m$ to pay the scaled conditional entropies. Each application of
\eqref{norm} preserves a full divergence for the next one. The last divergence is
nonnegative.
\end{itemize}

Suppose that in one merge we want contributions from several pairs whose endpoints
belong to the two children, one on each side. The pairs have disjoint endpoints in
that direction. If all previous exponents were at most $\mu<1$, each child's
reference dominates the $\ell^{1/(1-\mu)}$ norm of its selected leaf references.
This follows recursively by monotonicity of finite norms, also for the steps with
exponent zero. With shares $s_a>0$, $\sum_a s_a\le1$, H\"older gives the two bounds
$\sum_a s_a^\mu V_{a,i}\le B_i$, $i=0,1$, for the child references. Thus
\begin{equation}\label{share}
 g_\eta(B_0,B_1)\ge\sum_a s_a^\mu g_\eta(V_{a,0},V_{a,1}). \end{equation}
Indeed $g_\eta$ is homogeneous and superadditive by the triangle inequality, and
nondecreasing in each argument by the same inequality.
\src{formal/Frankl/RetainedLoss.lean}{The formal checks} use the supporting linear
form for \eqref{share}, proving the merge, share propagation and parallel-pair
inequalities separately.

For uniform shares among $K$ pairs the factor is $K^{-\mu}$. Let $\psi_\mu$
interpolate this decreasing convex function linearly between positive integers. For
a fixed pair, condition on $h$ earlier directions among $d-1$ others in a uniformly
ordered group of $d$. Use inactive directions as dummies. Suppose among $e$ pairs
at most $a$ can coincide initially in a pair of blocks. Then
\begin{equation}\label{collide}
 \E[K\mid h]\le
 \min\big\{e,\ a\,2^h,\ a+(e-a)_+h/(d-1)\big\}. \end{equation}
For $d=1$ omit the last fraction. Each other initial block pair that can ever join
the chosen pair requires at least one particular other direction to precede it, an
event of probability $h/(d-1)$. If the actual initial multiplicity is smaller than
$a$, substituting $a$ only increases the bound. At most $2^h$ initial classes fit.
Apply Jensen to $\psi_\mu$ and average over $h=0,\ldots,d-1$. This gives a common
factor for the $e$ pairs. The random order serves only to average valid bounds on
the same quantity.

\section{Lifting pairs on sixteen columns}\label{lift}
Number the low directions $1,\ldots,r$ from the back. If all have at least nine
edges, use nine in each including the mark and the four bases in Lemma~\ref{bases},
with $(d,e,a)=(r,9,1)$ in \eqref{collide}. Otherwise let $b$ be the first index
with at most eight edges. Call this the pivot. Use one group $1,\ldots,b$ and a
second $b+1,\ldots,r$, in that order in Section~\ref{merge}. The second group may
be empty.

For $j<b$ use nine actual edges including those five. In direction $b$ use all its
edges, numbering five to eight. In both cases $d=b$ and $a=1$. After deleting the
pivot, each direction $j>b$ has at least $t_0$ projected edges, where $t_0=11$ for
five to seven pivot edges and $t_0=9$ for eight. This follows from the
\src{rows/double.md}{double deletion bound}.

\subsection{A lift with disjoint endpoints}

Fix $j>b$. A projected edge has lower endpoint $A$ and upper $A+j$ omitting the
pivot, where $A+j$ denotes adjoining $j$. If the lower endpoint lifts with $b$ and
the upper only without $b$, union gives the upper with $b$ as well. Always choose a
true $j$-edge if one exists. Otherwise the only lifts are $A$ and $A+j+b$. Both
$A+b$ and $A+j$ are missing. The lower endpoint of such a diagonal cannot be the
mark of $b$ or $j$ since these marks have true edges. It cannot be a different
mark, since the upper endpoint would still miss the marked column. The same
argument excludes other marks at the lower end of a true edge. Singletons and
two-element rows are impossible, so even a diagonal avoids the empty row.

A diagonal lies inside one input history at $j$, since $b$ is read \emph{after}
$j$. Its score increment lies in $[w_j,2w_j]$ by the ordering of weights. In the
output calculation $b$ has already been merged, even if it was inactive. Thus this
pair qualifies in both calculations.

Keep five true edges including the mark and the four \src{rows/cover.md}{covering
bases}. If these project to $5-u$ distinct pairs, then $0\le u\le2$. Add $t_0-5+u$
projected pairs outside their images and lift them as above. Distinct images give
disjoint endpoints and the original five pairs already have disjoint endpoints. We
have $e=t_0+u$ pairs, with $d=r-b$ in \eqref{collide}. Once the first group is
gone, an initial block pair of the second group contains at most $2^{b-1}$ distinct
images, since only the $b-1$ first-group bits other than the pivot vary. Allow the
$u$ repetitions in addition, so $a=2^{b-1}+u$. Take the minimum over the three
possible $u$.

Another choice keeps three true edges with distinct images including the mark. Add
$t_0-3$ other pairs. This gives $(d,e,a)=(r-b,t_0,2^{b-1})$. We use the larger of
these two lower estimates. The \src{formal/Frankl/LiftEdges.lean}{lift and
collision proof} verifies the selection and multiplicity arguments on families of
sets.

To see why three images can always be kept, a projected pair has at
most two true preimages. The five specified edges therefore have
at least three images, one from $M_j$. In either selection collisions
are counted only after the pivot group has been removed. For example,
if the pivot has seven edges and $u=1$, one keeps five true edges and
adds seven images, using the bound $a=2^{b-1}+1$ for twelve pairs.
Counting just the eleven images as parallel true edges before removing
the pivot would not justify both entropy estimates.

\subsection{Prices for one direction}
Write the adjusted mark price as $\ell(w_j)+\rho w_j$. The compensating
term for the other marks is given in Section~\ref{feedbacksec}.
Use the \src{rows/proof-zh.md}{trial estimates} and the
\src{rows/weighted.md}{capped input estimate}. In \eqref{norm} use $\eta=1/T$ for
all active low merges, so $\mu=\eta$ suffices in \eqref{share}. For a trial
coefficient $\alpha$ and an averaged factor $d_*$ from \eqref{collide}, the
ordinary price with lower score $s$ and increment $w$ is
\[
 \alpha_+\,\mathcal H(F(s),F(s+w))/h_+
 +d_*g_\eta(V(s),V(s+w))+g(s)/r .
\]
Here $\alpha_+=\max(0,\alpha)$ and the factor $1/h_+$ uses $M\ge m$. For the mark
at $1-w_j$ use its own adjusted mark price in place of the last term. For a
negative trial coefficient keep its loss once per position using the trial upper
bound on $b$. For the extra pairs in the second group take the whole interval
$w_j\le w\le2w_j$, restricted by $s+w\le1$. Test the cap with $\min(1,2w_{j,+})$ in
this group. All selected ordinary lower endpoints are distinct within each
direction. This justifies the $1/r$ share, including when the direct bound replaces
the merge at some positions.

For five selected true edges containing the four bases of
Lemma~\ref{bases}, use~\eqref{coverage}. Add $\kappa s/2$ to each
of the two lower base prices, subtract $\kappa s$ from each of the
two upper base prices and add $\kappa(1-w_j)$ once. These changes
increase the sum by at most $\kappa\sigma/2$. On sixteen columns
take $\kappa=\min(.700,2t/r)$, so $t\sigma/r$ covers any increase.
For exactly five edges at the pivot use $.800$ without spending any
degree slack. Minimize each price over its allowed scores and test
also the unshifted sum. Only the selection retaining all four bases
uses this shift.

\subsection{More than sixteen columns}
Use one low group. On directions with six, seven or at least eight
edges take six, seven or eight, respectively, including the mark
and covering bases. Use~\eqref{collide} with $d=r$, $a=1$ and the
corresponding number of pairs, and shift with
$\kappa=\min(.800,2t/r)$. A row that is a base in $s$ directions
generates by unions a cube of dimension $s$ above it. Each of the
directions has at least $2^{s-1}$ edges. Thus an ordinary base used
in any direction having at most seven edges is used in at most three
directions altogether. For such directions replace $r$ by $\min(3,r)$
in the ordinary slack denominator, keeping $r$ in other directions.
When~\eqref{retained} is used all ordinary slack terms are omitted.

For exactly five edges use the
\src{rows/weighted.md}{weighted discount}. Choose one representative
from each of $N\setminus L,B\setminus C,C\setminus B$ in
Lemma~\ref{bases}. In increasing bit significance these give codes
$0,1,3,5,7$ on $L,N,B,C,M_j$. Assign masses $1,1,6,6,14$ to the
five codes and normalize within each coinciding class to get shares
in~\eqref{share}. In a random order insert representatives outside
the active directions as dummy steps. Two pairs already together
must agree on representatives yet to appear. Enlarge the denominator
to the total mass of codes satisfying this necessary condition.
The preceding subset of representatives is empty or full with
probability $1/4$ each, and each other subset has probability $1/12$.
Average the resulting factors, using the smaller within $L,N$ and
within $B,C$, and a separate value for $M_j$. Here $\kappa=.800$
uses no degree slack.

\section{Middle positions on fifteen columns}\label{middle}
For the low positions take fifteen true edges, including the mark. Apply
\eqref{collide} with $(d,e,a)=(r,15,1)$ and the prices in Section~\ref{lift}
without the shift. As usual no low-position factors are needed for $r=0$.

The following estimate uses all fifteen available edges at a middle position. Fix a
common coefficient $a$ in $\{1.2,1.3,\ldots,2.6\}$. Price $M\Delta+ab$ at each
middle and high position, discarding the extra nonnegative term at low positions.
The total increase is at most $a(H(X)-H_I)$. The
\src{rows/advance.md}{high-position recursion} adds $a$ times the left endpoint of
each entropy interval, and we use the \src{rows/lift.md}{corrected upper bound} for
$H(X)$.

\subsection{A lower bound for a middle position}

Use the \src{rows/proof-zh.md}{scalar estimate} with no forced absence to get
$\Delta\ge z b$ throughout one interval $[l,h]$ of width $.00025$ in $[0,.694]$.
The direct lower bound is $(Mz+a)l$. When $l<.075$ also use $\eta_m=1/16$ and
$\kappa\in\{0,.01,\ldots,.13\}$. Write $\bar\lambda=\varphi(1-p_-)$. Then
\[
 M\Delta+ab\ \ge\
 M\eta_m b' + M\kappa b+
 \big[M((1-\eta_m)z-\eta_m\bar\lambda-\kappa)+a\big] b .
\]
Use the lower endpoint of the interval for the last term if its coefficient is
nonnegative and the upper endpoint otherwise. Price fifteen true edges on the first
two terms. Each gets
\[
 \frac{\kappa}{h_+}\mathcal H(F(s),F(s+w))
    +15^{-\mu}g_{\eta_m}(V(s),V(s+w)).
\]
Here $\mu=\max(\eta_m,1/T)$ for $r>0$ and $\mu=\eta_m$ otherwise. The input uses
disjoint pairs whose two endpoints have the same input history. The output uses
\eqref{norm} and \eqref{share}, with the middle group processed after the low
group. At most fifteen of our pairs can contribute in one merge. Count the mark
separately, adding the unused part of its mark price after the common mark
allowance. Use no ordinary slack. The best valid choice on each interval, minimized
over all intervals, gives $f$. If a position uses its direct estimate, leave it
inactive. Otherwise retain its output entropy in the middle group.

\subsection{Returning the prefix credit}

When $H_0=0$, deduct $aH(X)$ with no refund. For positive $H_0$ the stronger
calculation is used only in $.380\le p_-\le p_+\le.445$, with $H_0\ge.930$. Each
required nonempty prefix has a pair of distance at least $.200$, so $H_I\ge.930$ by
the \src{rows/weighted.md}{four-vertex bound}. For adjusted lists,
\[
 aH_I+M\cdot .00132(H_0-H_I)_+
 \ \ge\ a\cdot .930+\min(a,M\cdot .00132)(H_0-.930).
\]
At $H_0=.930$ the right side is valid even without adjustment. Use this right side
for the refund with the following caps. Count $n-3-k$ middle positions. The empty
list supplies three additional positions, so cap the refund at $3f$. For
$H_0=1.500$ an unadjusted pair gives one additional position, so also cap at
$f+.930a$. In cases with a shorter list the extra positions are counted only
through these caps. The \src{rows/weighted.md}{earlier $.830$ calculation} and zero
additional credit are also available.

For completeness, in the earlier method with $a=.830$ one uses
only the marked edge when the entropy interval starts below $.008$.
Keep $M\eta b'$ at $\eta=1/T$, $T\in\{8,9\}$, and use
$\min(0,[M((1-\eta)z-\eta\bar\lambda)+a]h)$ for the residual
on $[l,h]$. With one pair in this direction no discount is required.
Other intervals use $(Mz+a)l$. The nonnegative common minimum after
the mark adjustment can also be used in the larger dimensions.
The refund for the empty prefix requires $3f\ge aH_0$, otherwise
omit this method. For an unadjusted pair where $H_0=1.500$ lower the
credit to $.930a$ if $f<a(1.500-.930)$.

\section{Joint accounting and the finite check}\label{feedbacksec}
Put $n_0=n$ for $n=15,16$. For $n\ge17$ start at $17$ and increase
$n_0$ while the total entropy test below fails at that dimension
using the original ceilings. In the row estimate let $c'=c_0-c_2$
and let $f'$ bound the cost per extra column from the power tests.
The change in the scaled lower bound per column is at least
$(M/m)c'-Mf'\ge c'-Mf'$, using $c'\ge0$. The target already pays
for a possible negative difference through $n\le D$. Thus one
may reduce it further by $(n_0-17)\max(0,c'-Mf')$. Count at least
$n_0-3-k$ middle positions.

On $\omega\in[l,u]$ choose $\lambda_*\ge0$ and $\rho\le\lambda_*$,
possibly negative. For $0\le L_*\le\inf_w(\ell(w)+\lambda_*w)$,
allow $\ell(w_j)+\rho w_j$ on each low position and add
\[
 (n_0-r)L_*-\lambda_*+(\lambda_*-\rho)l
\]
to the fixed total. This follows since
$\rho\omega+\lambda_*(1-\omega)\le\lambda_*-(\lambda_*-\rho)l$.
Use the right endpoint of a weight cell for $\rho w_j$ when
$\rho<0$. An additional middle mark earns only the residual
$\ell(w)+\lambda_*w-L_*$. The trials fix the actual pivot type
before changing any entropy estimate.
\subsection{Updating the ceilings}
For clarity we record the logical condition on the numerical trials.
Fix the order, the number of low positions, the output fraction and
the interval for total low weight. Transfer a linear price $\rho w_j$
to each low mark, accounting for the total price and the outside marks
as in the \src{rows/lift.md}{feedback argument}. Put
$D_j=M\Delta_j+\ell(w_j)+\rho w_j$. Write $A_*$ for the fixed part
including the high and middle positions and the compensating
corrections. Include any prefix credit or internal reduction only once.

A proposed $z_j$ may use the edge argument under the local hypothesis
$D_j<z_j$. For any prescribed subset use $D_j$ directly on that
subset. Elsewhere charge edges precisely at the positions with
$D_j<z_j$. The joint argument above gives the lower estimate
$A_*+\sum_j z_j$ with the prescribed terms replaced by $D_j$.
Thus, assuming $\mathcal L\le\targ$, prescribing position $j$
alone yields
\begin{equation}\label{feedback}
 D_j\le \targ-A_*-\sum_i z_i+z_j=:U_j .
\end{equation}
On a weight cell with $\ell(w_j)+\rho w_j\ge v_j$ and
$\Delta_j\ge s_j b_j$, $s_j>0$, discard $v_j>U_j$.
Otherwise take the minimum of $y_j$ and an upward rounding of
$(U_j-v_j)/(Ms_j)$. Use the
maximum over surviving cells. Retain the best valid lower estimate
at each position and recompute as needed. Finish the first pass
before comparing sums because the price may be negative. Every
ceiling is justified under the same supposition. At any full pass
the necessary test
\[
 \log(m_0 h_-)+1.78p_-+3.27W_--\frac{L_0\log L_0}{m_0h_-}
       \le (n-r)h_2(p_+)+\sum_{j=1}^r y_j
\]
follows from \eqref{inputentropy} and the chain rule, starting at
$y_j=\theta_j$. Failure rules out the branch. It supplies no
additive credit to \eqref{objective}.

For $n\ge17$ use only the initial ceilings for this dimension test.
For $n=15,16$ repeat the test with tightened ceilings. A local
trial at price $z_j$ starts under $D_j<z_j$ and iterates the scalar
bound using $b_j\le(z_j-v_j)/(Ms_j)$ on cells with $s_j>0$.
If $D_j<z_j$, the pair calculation must supply a lower bound
$z_j$ on the sum of this direct term and its share of the joint
gains. Otherwise $D_j$ alone suffices. The direct term can thus
remain below $z_j$ even when the trial succeeds. Every
position using the direct estimate retains its actual edge count
and its place in the chosen groups. The simultaneous justification
for any remaining active subset is Section~\ref{merge}.

\subsection{Finite checks and conclusion}\label{computations}
The \src{rows/band.cjs}{generator} refines the
\src{rows/lift.cjs}{previous 1815 boxes}. In units of $.001$ split
the $p$ ranges at 419 and 423 for original indices 1536 and 1594,
respectively. In 1625 and 1735 split $p$ at 440 and 443 and $W$ at
211. Raise the lower $W$ endpoint only by the rounded-down Jensen
bound $W\ge p^2$. For each of the three dimension ranges this
gives 1827 boxes. The \src{rows/band.json}{comparison parameters}
include five additional \src{rows/band-triples.txt}{signed tests}
with $H_0=1.650$ and $c_*=.003$. Their comparison trees have
$4\,957\,707$ nodes altogether.

The \src{rows/band-suffix.txt}{suffix transcript} reports the following
counts. The direct column counts boxes with a negative target.
The other columns count cases tested for each suffix length.
\[
\begin{array}{crrrr}
\toprule
 n & \text{Direct}&k=7&k=8&k=9\\
\midrule
 15&520&10\,456&--&--\\
 16&525&83\,264&53\,217&--\\
 \ge17&532&--&14\,940&3660\\
\bottomrule
\end{array}
\]
These counts include alternative hypotheses. For $n=16$ each schedule
has $\sum_{r=0}^k(1+2r)=(k+1)^2$ cases, from the no-pivot
alternative and the two lower bounds on projected edges at each
possible pivot. There are also 656 direct thirteen-column checks.
The $14\,940$ cases for $n\ge17$ comprise 8361 unconditional,
3294 with prefix credit, and $3276+9$ with the modified reference.
Seven other applications of~\eqref{retained} close directly.
The smallest reported positive margin among the schedule rows is
$1\,467\,762$ in units of $10^{-11}$. Some margins are capped,
and the entropy feasibility tests and the target tests measure
different inequalities.

Thus the finite tests exclude every branch, by impossibility of
the entropy constraints or by~\eqref{objective}, contradicting
\eqref{master}. This rules out the fifteen remaining odd sizes
from 701 to 729. The parity reduction and the deletion to
$2d_3^*+1$ rows prove Theorem~\ref{size}. \hfill$\square$

\section{Reproduction and verification scope}\label{repro}
This version refers to the \tree\ at the following revision.
\begin{center}\small\texttt{\rev}\end{center}
The following Bash commands run from the repository root with
Node.js 18 or later, Python 3.10 or later, and a C++20 compiler.
Allow approximately 190 MB for each of three streams, plus the
ledger files. The earlier comparisons and the free-set inputs have
separate \src{rows/verification.md}{row} and
\src{free/verification.md}{free-set} instructions. In particular
the new signed tests do not repeat every inherited comparison.
\begingroup\footnotesize
\begin{verbatim}
set -euo pipefail
work=$(mktemp -d)
python3 -IBS free/nine.py | diff -u free/nine.txt -
node rows/band.cjs --test --exact
node rows/band.cjs --comparisons --exact | diff -u rows/band-triples.txt -
for n in 15 16 17; do
    node rows/band.cjs --stream "$n" --exact > "$work/s$n"
    node rows/band.cjs --stream "$n" --split | cmp "$work/s$n" -
    node rows/band.cjs --ledger "$n" --split > "$work/l$n"
done
(cd "$work" && sha256sum s15 s16 s17)
python3 -IBS rows/band_audit.py "$work/l15" "$work/s15" \
    "$work/l16" "$work/s16" "$work/l17" "$work/s17" | diff -u rows/band-audit.txt -
for method in grid rational; do
    flags=()
    if [ "$method" = rational ]; then flags+=(-DRATIONAL_HULL); fi
    g++ -std=c++20 -O3 -Wall -Wextra -Werror \
        -fsanitize=signed-integer-overflow,shift,integer-divide-by-zero \
        -fno-sanitize-recover=all "${flags[@]}" rows/band.cpp -o "$work/$method"
    for n in 15 16 17; do
        "$work/$method" "$n" < "$work/s$n"
    done | diff -u rows/band-suffix.txt -
done
\end{verbatim}
\endgroup
The expected SHA-256 digests of the streams with LF endings are
\begingroup\footnotesize
\begin{verbatim}
63c32b5ca0d1e00c9ffb74eaf1369d51c0f35a0926d10483ac7ae4d588fdccf9  s15
67fa854078ca7a9ae9cee6ba7b6124b3ae1354db1a75d8d0b8f3b547f4265744  s16
236b7454b6f70bd1c87159ce9ce16e9b4bd63af5bf63fab8ff1ff6d54a1144bb  s17
\end{verbatim}
\endgroup
The \src{rows/band_audit.py}{row audit} reconstructs the reference and
row score for 1865 distinct tables indexed by box, at 4001 nodes
each. It uses rational arithmetic and directed integer operations at
scale $10^{36}$ with 64-digit decimal logarithms and exponentials
enclosed by adjacent values. It checks maxima, curvature corrections
and the target over all fifteen odd sizes. The earlier audit routines
are reused for the empty-row adjustment, entropy lower bound and
extra-column cost. The \src{rows/band-audit.txt}{recorded run}
covers 5481 records and rejects six deliberately altered values in
each dimension range.

The \src{rows/band.cpp}{suffix checker} uses fixed-point arithmetic at
scale $10^{11}$. To bound an ordinary pair in a weight cell $i$ and
a score cell $j$, take a mesh of denominator $G$ dividing $4000$.
The upper score lies in cell $j+i$ or $j+i+1$ for a true edge. For
a projected lift allow through $j+2i+2$, truncating at one. Use the
minimum reference over these cells and the lower input mass at the
upper endpoint of their union. Since $\HH$ and $g_\eta$ are concave,
homogeneous and coordinatewise nondecreasing, one may evaluate them
on lower mass bounds by linear interpolation from below in the ratio
of the smaller argument to the larger, with denominator $1000$.
At the mark the scores are $1-w_j$ and one. The mesh denominators
used are $100,200,400,500$. The tighter tests split $\omega$ at
$.500,.560,.610,.660,.720,.780,.860$ and perform up to four passes. Its affine minima are computed either by storing
integer switch points or by exact cross products and binary search
on neighbouring lines. These variants share the remainder of the
calculation. The transcript counts the first successful method in
each case. Separate \src{formal/Frankl/TwoBases.lean}{covering},
\src{formal/Frankl/LiftEdges.lean}{lifting} and
\src{formal/Frankl/RetainedLoss.lean}{divergence} files address
particular mathematical steps. They do not establish that the
finite programs implement the written argument correctly.

\paragraph{Checks repeated for this version.}
The rational internal-row calculation, the three covers of 1827 boxes
and the five rejection tests were repeated. The supplementary
\src{rows/cover.cpp}{C++} and \src{rows/cover.py}{Python} checks on
small families of bases agreed with their logs. These enumerate local
configurations and do not replace Lemma~\ref{bases}.

All five new signed comparisons were repeated in exact mode. Together
they visited 4,957,707 nodes, with the same per-index counts and depths
as in Appendix~\ref{signed}. In a supplementary faster rounding mode,
index 707 required two extra nodes. Both runs discharged the pointwise
inequality. Only the exact counts enter our table.
The three streams regenerated in exact mode match the digests above.
The exact cross-product suffix computations matched the archived log.
The integer switch-point implementation also matched that log.
The independent row audit and some inherited checks are reported
from the archive. The formal files cited above were rebuilt with
Lean 4.37.1 for selected local steps.

\paragraph{Provenance and limitations.}
This preprint develops the \src{rows/band.md}{731-row research note},
reusing parts of the analytic exposition of~\cite{previous,proj}.
The 653-row and 701-row bounds are earlier results. The increment
treated here is the exclusion of the subsequent fifteen odd minima.
OpenAI Codex generated most of this manuscript, including its
mathematical reasoning and computational exposition. There has been
no independent human peer review. Neither the
full deduction nor the finite computation has been formally verified
end to end.

\clearpage
\appendix
\section{The five additional signed comparisons}\label{signed}
Here is the averaging argument from the
\src{rows/triples-zh.md}{three-column calculation}, with parameters
for the five new tests. Let $d,e,f$ denote the three pairwise distances
$T_{ij}$ of an independently sampled ordered triple, relabelled so
$d\ge e\ge f$ when testing a point. Write $\mu=\E T_{ij}=p-W$.
We require
\begin{equation}\label{compare}
 \Gamma_I^*-B\E T_{ij}^2\ge-BC\mu-a(p)
\end{equation}
for the maximizing prefix. The table specifies the intervals of $p$
and $\mu$, the two values of the affine function $a$ at the ends of
the $p$ interval, and the size of the archived directed test. All
five use $H_0=1.650$, $c_*=.003$, $\tau=4.8$, $\epsilon=.0009$
and $\alpha=.98$.
\[
\begin{array}{crcrrrr}
\toprule
\text{Index}& [p_-,p_+]&[\mu_0,\mu_1]& B&C&
 10^5(a(p_-),a(p_+)) &\text{Nodes}\\
\midrule
702&[.429,.445]&[.226,.250]&6&.255&(2490,2990)&2\,273\,545\\
703&[.444,.448]&[.226,.250]&6&.255&(2980,3250)&966\,109\\
704&[.417,.425]&[.227,.250]&6&.255&(2020,2260)&619\,001\\
707&[.405,.410]&[.220,.230]&6.3&.265&(367,590)&772\,752\\
708&[.404,.407]&[.222,.228]&6.3&.265&(263,391)&326\,300\\
\bottomrule
\end{array}
\]

Set $V_*=p_+(1-p_+)$ and view the vectors
$v_i=(\ind_{\{i\in X\}}-p,\sqrt{V_*-p(1-p)})$ in
$L^2(\nu)\oplus\mathbb R$. Then
$\langle v_i,v_j\rangle=V_*-T_{ij}$ and
$\|\sum_iw_iv_i\|^2=V_*-\mu$. For fixed endpoints of an edge $d$,
averaging the two other distances over the third point gives
\[
 \E(e+f\mid i,j)\ge L(d):=2V_*-\sqrt{(4V_*-2d)(V_*-\mu_0)}>d .
\]
The first inequality is Cauchy--Schwarz applied to $v_i+v_j$ and
the weighted mean. The second uses $d\le p_+<2\mu_0$ and
$V_*>\mu_0$.

For a scalar budget $x\ge0$ put $b_0=2-\tau\mu_1>0$,
$k_0=2+\tau\mu_1$ and define
\begin{align*}
 g_d&=d\pos{d-C},\qquad n_d=d\pos{C-d},\qquad
 R_d=b_0xg_d+\tau d x^2,\\
 U_d&=g_d(g_d+\epsilon)-R_d,\qquad h_d=\pos{-U_d},\\
 A_d&=g_d(g_e+g_f)-R_d+
   \frac{\pos{U_d}}{L(d)-d}(e+f-L(d))-k_0 x n_d .
\end{align*}
Define the other terms cyclically. The finite test on a triple $J$
at $x=(\max(0,\Gamma_J^*)+a(p))/B$ is
\begin{equation}\label{pointtest}
 \sum_{\rm cyc}A_d+\mathcal J\le0,\qquad
 \mathcal J=\begin{cases}
 \alpha(1-f/V_*)(h_d+h_e),& f\le V_*,\\
 -\dfrac{2\alpha}{V_*^2}\displaystyle\sum_{\rm cyc}
   \sqrt{h_dh_e}\,[V_*(f-V_*)+(d-V_*)(e-V_*)],&f>V_*.
 \end{cases}
\end{equation}
The left side decreases weakly with $x$. Indeed for $\beta\le1$,
\[
 A_d+\beta h_d
 =g_d(g_e+g_f-g_d-\epsilon)+(1-\beta)\min(U_d,0)
 +\frac{e+f-d}{L(d)-d}\pos{U_d}-k_0 x n_d .
\]
The coefficient of the positive part is nonnegative by the triangle
inequality. For $f\le V_*$ take $\beta=\alpha(1-f/V_*)$ on the long
two sides and zero on the third. Otherwise $\mathcal J$ itself is
nonincreasing. For $d\le C$ the left side at $x=0$ vanishes.
Thus use the common $x=(\Gamma_I^*+a(p))/B$ even for repeated
columns.

To average~\eqref{pointtest}, project the other two vectors
orthogonally off the vector at each vertex. At the vertex incident
to sides $d,e$ their projected inner product is
$P=V_*-f-(V_*-d)(V_*-e)/V_*$. Multiply by $2\alpha z_dz_e/V_*$,
where $z_d=\ind_{\{d>V_*\}}\sqrt{h_d}$. With that vertex fixed
the mean is nonnegative by conditional independence, as a multiple
of the squared norm of a mean vector. The sum over vertices equals
$\mathcal J$ for $f>V_*$. Otherwise at most one term survives
and $P\le V_*-f$ for that term, so the sum is at most $\mathcal J$
by $2\sqrt{h_dh_e}\le h_d+h_e$. Hence $\E\mathcal J\ge0$.

Now use the original unsorted edges when averaging the symmetric sum.
The term involving $e+f-L(d)$ has nonnegative expectation. Products
on adjacent edges have mean at least $(\E g_d)^2$ by conditioning
on their common point. Writing $U=\E g_d$ and $N=\E n_d$ gives
\[
 2U^2\le b_0xU+\tau\mu x^2+k_0xN,\qquad
 (U-x)(2U+\tau\mu_1x)\le k_0xN .
\]
If $x=0$ then $U=0$. If $U>x>0$, the second factor on the left is
at least $k_0x$. In all cases $\E T_{ij}^2-C\mu=U-N\le x$,
which proves~\eqref{compare} from the pointwise test.

\paragraph{Finite domain.}
The \src{rows/triples.cjs}{comparison routine} uses coordinates
$(p,d,e,f,y)$ with $y$ the triple intersection probability.
The input cells in order of increasing number of ones are
\[
 1-d-e-f-y,\quad e+f-p+y,\ d+f-p+y,\ d+e-p+y,\quad
 p-d-y,\ p-e-y,\ p-f-y,\quad y .
\]
Output cells follow by squaring each all-absent marginal and
inverting by inclusion-exclusion. Start with $d\in[C,p_+]$,
$e,f\in[0,p_+]$, $y\in[0,p_+-C]$, then tighten by ordering, triangle
inequalities and nonnegativity of input cells. Use tangents for
input entropy and chords for output entropy, including the prefix
deductions. Bound~\eqref{pointtest} on the whole cell. Inconclusive
cells are bisected into overlapping closed halves. Reaching a
resolution or node limit is an error. These numerical inequalities
are part of the computational input to the theorem.


\begin{thebibliography}{9}
\bibitem{survey}
H.~Bruhn and O.~Schaudt, \emph{The journey of the union-closed
sets conjecture}, \href{https://arxiv.org/abs/1309.3297}{arXiv:1309.3297} (2013).
\bibitem{chase}
Z.~Chase and S.~Lovett, \emph{Approximate union closed conjecture},
\href{https://arxiv.org/abs/2211.11689}{arXiv:2211.11689} (2022).
\bibitem{gilmer}
J.~Gilmer, \emph{A constant lower bound for the union-closed sets conjecture},
\href{https://arxiv.org/abs/2211.09055}{arXiv:2211.09055} (2022).
\bibitem{previous}
S.~Huang, \emph{Counterexamples to Frankl's union-closed sets
conjecture need at least 653 sets},
\href{https://hexagonmath.org/2612.10096v1}{Hexagon 2612.10096v1} (2026).
\bibitem{long}
C.~D.~Long, \emph{Any counterexample to Frankl's conjecture has at least
601 sets and 16 elements},
\href{https://hexagonmath.org/2612.01184v10}{Hexagon 2612.01184v10} (2026).

\bibitem{proj}
S.~Huang, \emph{Rank tails, projections and a 701-set bound for
Frankl's conjecture}, \src{docs/frankl-projections-v1.pdf}{research
preprint, version 1} (2026).
\end{thebibliography}
\end{document}